\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\AtBeginDocument{\lefthyphenmin=2\righthyphenmin=3}
\hypersetup{pdftitle={Complete fermionic response realization and fixed-mode two-body obstructions},pdfauthor={Mark Gladden},pdfsubject={Complete canonical fermionic responses, physical realization, and interaction-order constraints}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\Qclass}{\mathcal Q}
\title{Complete fermionic response realization\\and fixed-mode two-body obstructions}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Which complete one-electron responses can be realized when every canonical fermion mode is counted? We derive two necessary inequalities for number-conserving two-body Hamiltonians on eight modes with a unique charge-four full-Fock ground and covariance $I_8/2$. They relate an absolute spectral moment to energy-weighted pole ranks and unobserved charged states. Two explicit rational responses violate the inequalities, although both admit eight-mode physical realizations of body order at most eight. One leaves eight dark dimensions in each adjacent sector. A family of exactly excluded responses nevertheless approaches an explicit bounded two-body response at finite frequency resolution; the distance estimates are upper bounds, not noise tolerances. With growing cell size, mode count, circuit depth and range, atom diameter, and body order, we also construct atomic-circuit realizations of normalized positive finite-matrix spectral targets with bounded, gapped energy support and weakly continuous momentum dependence, after common band folding and to any prescribed finite resolution. Every added channel is retained, and the added response is independently atom-realizable. A complete Green-winding example separates the Green invariant from charge Hall response. The physical proofs are analytic; the accompanying Lean development verifies conditional scalar consequences and weak-pole estimates.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Physical assumptions, metric limits, and the precise formal scope are specified in Sections~\ref{sec:model}, \ref{sec:weak}, and~\ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}
One-electron response data constrain interaction order only after the physical modes, allowed Hamiltonians and ground-state requirement have been specified. We study the response matrix of every canonical fermion mode in the model, including added orbitals. The chosen state must minimize the Hamiltonian on the full Fock space, rather than only within its charge sector. These requirements distinguish complete physical realization from the realization of a selected resolvent block.

At fixed eight-mode count and body order two, balanced complete response data obey an explicit necessary inequality. We construct physical responses that violate it, then show that weak positive poles preserve the exact exclusion while the finite-resolution response approaches a two-body model. With growing mode count, cell size and interaction order, a different conclusion holds: complete response realization is possible after adding independently physical atomic channels. The fixed-resource exclusion and growing-resource construction therefore address different comparison classes.

Auxiliary Hamiltonian constructions supply direct precedents. Gramsch, Balzer, Eckstein, and Kollar derive an impurity hybridization representation from Lehmann data~\cite[Sec.~II.D, Eqs.~(26)--(29)]{GramschBalzerEcksteinKollar2013}. Balzer and Eckstein reproduce physical-orbital propagators in a larger quadratic system under their displayed local-self-energy assumption~\cite[Sec.~II.B--D]{BalzerEckstein2014}. Gramsch and Potthoff complete orthonormal physical rows with virtual orbitals and recover the physical Green sector~\cite[Sec.~III.B, Eqs.~(17)--(20)]{GramschPotthoff2015}. Wang, Jiang, Dai, and Xie give a related projected-resolvent construction for pole-expanded local self-energies~\cite{WangJiangDaiXie2012}. Our growing-resource results additionally retain every added canonical response and require that the added block itself be independently atom-realizable.

The finite-dimensional ingredients also have precedents. Deutsch discusses independent transformations in adjacent charge sectors and their binomial dimensions~\cite[Sec.~IV]{Deutsch2022}. Pairault, S\'en\'echal, and Tremblay use ``Lehmann representable'' for positive real-pole data~\cite[Eq.~(25)]{PairaultSenechalTremblay2000}; here physical realizability additionally specifies the canonical probes and full-Fock ground. Sector traces belong to the spectral-distribution tradition of French and Ratcliff, presented in a recent form by Johnson and Keller~\cite{FrenchRatcliff1971,JohnsonKeller2025}. Energy-weighted one-particle sum rules, their modification by three-body forces, and matrix particle/hole moment reconstruction provide further context~\cite{Koltun1974,CarboneRiosPolls2013,TurkowskiFreericks2006,BackhouseBooth2022}. We derive the identities used here explicitly. The particular results studied are the same-mode rank-defect inequality, its complete physical violations, and the weak-pole comparator.

Green indices and interacting phases have also been shown to disagree~\cite{Gurarie2011,YouWangOonXu2014,HeWuMengLu2016,ZhaoMaiBradlynPhillips2023,PangburnGingras2026}. Our example combines complete probes, independently atomic added response, and finite-depth atomic-circuit dynamics; it does not introduce the general Green/Hall discrepancy. Priority for this precise conjunction and for the finite inequality remains unresolved. Appendix~\ref{app:literature} records the source comparison and remaining access limits.

\section{Complete response and resources}\label{sec:model}
For $n$ complex canonical fermions $c_i$, let $H$ preserve number $N=\sum_i c_i^\dagger c_i$ on the full $2^n$-dimensional Fock space. A nondegenerate ground $\psi$ has charge $q$ and energy $E_0$. The chemical potential is fixed in $H$ throughout a comparison. The complete zero-temperature response is
\begin{equation}\label{eq:lehmann}
G(z)=\sum_a\frac{R_a^+}{z-e_a}+\sum_b\frac{R_b^-}{z+f_b},
\qquad e_a,f_b>0,
\end{equation}
where $R_a^\pm\succeq0$ and $\sum_a R_a^++\sum_bR_b^-=I_n$. Equal energies are merged separately on each sign before ranks are taken. We use
\begin{equation}\label{eq:cov}
C_{ij}=\langle c_j^\dagger c_i\rangle,\qquad
C=\sum_bR_b^-,\qquad \tr C=q.
\end{equation}
The addition bright columns $A_i=c_i^\dagger\psi$ and removal columns $B_i=c_i\psi$ have Grams $A^\dagger A=I-C$ and $B^\dagger B=C^{\mathrm T}$. Thus the removal resolvent contribution is transposed. A selected orbital subblock is a different observation model: every physical canonical mode, including a mode called a flag or auxiliary, is counted here.

An \emph{atom} means a full finite Fock Hamiltonian with a unique charge-definite ground. A momentum-independent kernel need not be the complete response of such an atom. An \emph{atomic-circuit Hamiltonian} is obtained by conjugating a product of whole atoms by a finite-depth, finite-range charge-preserving circuit. Its ground may be entangled within that circuit orbit. The diameter of each whole atom is a resource.

Body order $k$ means at most $k$ creators and $k$ annihilators in each number-preserving monomial. In particular, two-body means quartic in canonical operators. At finite resolution we use
\begin{equation}\label{eq:metric}
d_\eta(G,F)=\sup_{\operatorname{Im}z\ge\eta}\norm{G(z)-F(z)}_{\rm op},\qquad \eta>0.
\end{equation}
For lattice kernels the supremum also includes Bloch momentum. The two kernels are compared after the same band folding when the cell is enlarged. This metric does not control zero-frequency values without additional estimates.

\section{A two-body response constraint}\label{sec:trace}
Write a general eight-mode two-body Hamiltonian as
\begin{equation}\label{eq:H}
\begin{split}
H&=\alpha I+H_1+H_2,\\
H_1&=\sum_{ij}h_{ij}c_i^\dagger c_j,\\
H_2&=\sum_{i<j,\,k<l}V_{ij,kl}c_i^\dagger c_j^\dagger c_lc_k,
\end{split}
\end{equation}
with Hermitian coefficient matrices. No time-reversal symmetry, coefficient bound, locality within the cell, or prescribed positive gap floor is needed for the following necessary condition.

Define the visible rank and rank-weighted energy sums and the absolute spectral first moment by
\begin{equation}\label{eq:rankdata}
\begin{aligned}
r_+&=\sum_a\rank R_a^+,&L_+&=\sum_a e_a\rank R_a^+,\\
r_-&=\sum_b\rank R_b^-,&L_-&=\sum_b f_b\rank R_b^-,\\
S&=\tr\left(\sum_a e_aR_a^++\sum_b f_bR_b^-\right).
\end{aligned}
\end{equation}
The positive sum $S$ is not the signed coefficient of $z^{-2}$ in the large-$z$ response.

\begin{theorem}[Eight-mode rank-defect condition]\label{thm:rank}
Suppose \eqref{eq:H} has a unique charge-four full-Fock ground with $C=I_8/2$. Let $\Delta\ge0$ be a lower bound on every nonground excitation energy. Its complete response satisfies
\begin{equation}\label{eq:ineq}
\begin{aligned}
210S&\ge9L_++5L_-+\Delta(840-9r_+-5r_-),\\
210S&\ge5L_++9L_-+\Delta(840-5r_+-9r_-).
\end{aligned}
\end{equation}
Setting $\Delta=0$ gives a necessary condition without a prescribed positive gap bound.
\end{theorem}

\begin{proof}
Put $e=E_0-\alpha$, $h=\tr(h_{ij})$, $v=\tr V$, and $t_j=\Tr_j(H-E_0)$, where the trace is over the \emph{entire} charge-$j$ sector. Each has dimension $\binom83=\binom85=56$. Determinant counting and the canonical anticommutation relations give
\begin{equation}\label{eq:traceids}
\begin{aligned}
t_3&=21h+6v-56e,\\
t_5&=35h+20v-56e,\\
S&=2h+v-4e.
\end{aligned}
\end{equation}
For completeness, a diagonal one-body monomial appears in $\binom7{j-1}$ charge-$j$ determinants and a diagonal pair monomial in $\binom6{j-2}$; off-diagonal terms have zero sector trace. The last identity follows from
\begin{equation}\label{eq:Phi}
\begin{split}
\Phi(H)&=\sum_i(c_iHc_i^\dagger+c_i^\dagger Hc_i)\\
&=8\alpha I+6H_1+4H_2+hI+d\Gamma(K),
\end{split}
\end{equation}
where $K$ is the one-index contraction of $V$ and $\tr K=2v$. Since $C=I/2$, $\langle H_1\rangle=h/2$ and $\langle d\Gamma(K)\rangle=v$. Also $S=\langle\Phi(H)\rangle-8E_0$ and $\langle H_1+H_2\rangle=e$, proving \eqref{eq:traceids}. Appendix~\ref{app:car} gives the contraction and assumption checks.

Eliminating $h,v$ yields
\begin{equation}\label{eq:elim}
\begin{aligned}
56e&=9t_5+5t_3-210S,\\
56(E_{\rm full}-E_0)&=210S-5t_5-9t_3.
\end{aligned}
\end{equation}
The rank of a residue cannot exceed the dimension of its charged eigenspace. Every remaining charged dimension, including a dark vector at a visible energy, costs at least $\Delta$. Consequently
\begin{equation}\label{eq:dark}
\begin{aligned}
t_5&\ge L_++\Delta(56-r_+),\\
t_3&\ge L_-+\Delta(56-r_-).
\end{aligned}
\end{equation}
The vacuum has energy $\alpha$, so $e\le-\Delta$; the full state has energy $\alpha+h+v$, so $E_{\rm full}-E_0\ge\Delta$. Inserting \eqref{eq:dark} into \eqref{eq:elim} proves \eqref{eq:ineq}. The constant is $56(9+5+1)=840$; the extra $56\Delta$ is the vacuum or full-state constraint.
\end{proof}

These inequalities are necessary, not sufficient. Unobserved states cannot repair a violation because their trace coefficients are positive. Equality between visible and full traces requires saturation and must not be inferred from the response alone. Full-Fock order and balanced covariance are essential: positive adjacent-sector poles can occur above a metastable state, and unbalanced covariance adds a Hamiltonian-dependent correction. Both failures have explicit controls in Appendix~\ref{app:car}.

\section{Explicit physical violations}\label{sec:targets}
Let $P_a$ project onto physical modes $2a,2a+1$, for $a=0,1,2,3$. For $k=6$ or $7$, define $j=4t+a$, $0\le t<k$, and
\begin{equation}\label{eq:target}
\begin{aligned}
E_{4t+a}&=\begin{cases}1+a/100,&t=0,\\3+(4t+a)/100,&t\ge1,\end{cases}\\
w_0&=\tfrac12-(k-1)\epsilon,\qquad w_t=\epsilon\quad(t\ge1),\\
G_{k,\epsilon}(z)&=\sum_{a=0}^3\sum_{t=0}^{k-1}w_tP_a
\left(\frac1{z-E_{4t+a}}+\frac1{z+E_{4t+a}}\right).
\end{aligned}
\end{equation}
Here $0<\epsilon<1/[2(k-1)]$. Each pair's weights sum to $1/2$, so normalization is complete and $C=I_8/2$. At $\epsilon=10^{-3}$ the low weights are $99/200$ and $247/500$. The exact data are
\begin{equation}\label{eq:numericdata}
\begin{array}{c|cc}
 & k=6 & k=7\\ \hline
r_+=r_- &48&56\\
L_+=L_-&3338/25&3989/25\\
S&5181/625&26017/3125\\
(9L_++5L_--210S)/56&1147/500&10837/1250
\end{array}
\end{equation}
Both bottom entries are positive, contradicting $e\le0$ through \eqref{eq:elim}--\eqref{eq:dark}. Thus neither response can come from \emph{any} same-eight-mode number-conserving two-body Hamiltonian with the stated full-Fock ground. The $k=6$ target leaves eight dark dimensions in each adjacent sector; the $k=7$ target saturates both. Here $k$ counts poles per Kramers pair per sign: the complete matrix has $4k$ distinct poles on each sign, or $8k$ in total. No time-reversal assumption is used to exclude competitors.

\subsection{Direct realization on the same eight modes}
To show that the targets are physical, rather than merely positive rational functions, use
\begin{equation}\label{eq:cat}
\psi=\frac{\ket{0123}+\ket{4567}}{\sqrt2}.
\end{equation}
Physical time reversal exchanges $2a\mapsto2a+1$ and $2a+1\mapsto-2a$ on creators, fixes the vacuum, and squares to $(-1)^N$. The state \eqref{eq:cat} is invariant and has covariance $I_8/2$. Each bright vector $c_i^\dagger\psi$ or $c_i\psi$ is one signed determinant divided by $\sqrt2$.

Each adjacent sector, of charge three or five, comprises 28 determinant Kramers pairs. For each $a$, select its bright pair and $k-1$ unused pairs. This uses $4k\le28$ pairs. Set $v_t=\sqrt{2w_t}$, $u=e_0-v$, and
\begin{equation}\label{eq:householder}
O=I-\frac{uu^{\mathrm T}}{1-v_0}.
\end{equation}
Because $v^{\mathrm T}v=1$, $u^{\mathrm T}u=2(1-v_0)$, and $v_0<1$, the real symmetric matrix $O$ is orthogonal and sends $e_0$ to $v$. Mix the selected whole Kramers pairs by $O\otimes I_2$ in each sign sector. If $W_\pm$ collect these columns and $D_\pm$ assign the energies in \eqref{eq:target}, the full Hamiltonian is
\begin{equation}\label{eq:realization}
\begin{split}
H_k={}&2(I-\ket\psi\bra\psi)\\
&+W_+(D_+-2I)W_+^\dagger
 +W_-(D_--2I)W_-^\dagger.
\end{split}
\end{equation}
The two images lie in different charge sectors. The row amplitudes of $W_\pm^\dagger A$ and $W_\pm^\dagger B$ are exactly $\sqrt{w_t}$ in the relevant pair, which proves \eqref{eq:target} for all eight probes.

The unique ground is \eqref{eq:cat}; the gap is one and the full widths are $323/100$ and $327/100$. Unused states have energy two. Real mixing of whole pairs preserves time reversal. The construction has exactly eight modes and 256 Fock states, with no neutral ancilla or omitted channel. Every number-preserving matrix on these modes has a normal-ordered expansion of body order at most eight~\cite{BachRauch2019}. Thus the required minimum order is greater than two and no greater than eight; no sharper minimum is established. The construction uses standard finite-sector freedom~\cite{Deutsch2022}, but directly supplies the physical bright vectors and complete response rather than an externally chosen probe map.

\section{Weak poles and finite resolution}\label{sec:weak}
An exact violation of \eqref{eq:ineq} need not imply a large response distance. We now construct a two-body limit within a bounded comparison class, retaining all eight physical probes.

For a physical pair write $N_a=n_{2a}+n_{2a+1}$, $D_a=n_{2a}n_{2a+1}$ and $p_a^\dagger=c_{2a}^\dagger c_{2a+1}^\dagger$. Put $t=1/2$ and $E_a=1+a/100$. On the disjoint pair-pairs $(a,b)=(0,1),(2,3)$ define
\begin{equation}\label{eq:H0}
\begin{split}
H_{ab}={}&(E_a-t)(N_a-2D_a)+(E_b-t)(N_b-2D_b)\\
&-t(p_a^\dagger p_b+p_b^\dagger p_a),\qquad
H_0=H_{01}+H_{23}.
\end{split}
\end{equation}
Each four-mode block has the unique charge-two ground $(\ket{aa}+\ket{bb})/\sqrt2$ at energy $-t$. Empty and full states have energy zero; the opposite cat has energy $t$. The one- and three-particle states have energies $E_a-t$ or $E_b-t$, and states with one particle in each pair have energy $E_a+E_b-2t$. These exhaust its 16 states.

Thus $H_0$ has a unique charge-four ground at $-1$, full-Fock gap $1/2$, width $153/50=3.06$, and $C=I_8/2$. Its complete response is
\begin{equation}\label{eq:G0}
G_0(z)=\frac12\sum_{a=0}^3P_a
\left(\frac1{z-E_a}+\frac1{z+E_a}\right).
\end{equation}
It is a number- and physical-time-reversal-invariant two-body model.

For the family \eqref{eq:target}, the forced lower expressions for the ground energy relative to vacuum are
\begin{equation}\label{eq:weakenergy}
\begin{aligned}
\mathcal E_6(\epsilon)&=\frac{293}{100}-636\epsilon,\\
\mathcal E_7(\epsilon)&=\frac{236}{25}-\frac{3852}{5}\epsilon.
\end{aligned}
\end{equation}
They remain positive for sufficiently small positive $\epsilon$, so the exact exclusions persist. Yet
\begin{proposition}[Weak-pole upper bound]\label{prop:weak}
For each $\eta>0$ and $k=6,7$,
\begin{equation}\label{eq:weakbound}
d_\eta(G_{k,\epsilon},G_0)\le\frac{2(k-1)\epsilon}{\eta}.
\end{equation}
\end{proposition}
\begin{proof}
For real $a,b$ and $z=x+iy$, $y>0$,
\begin{equation}\label{eq:residentity}
|z-a|^2|z-b|^2-y^2(a-b)^2
=\bigl[(x-a)(x-b)+y^2\bigr]^2.
\end{equation}
Therefore $|(z-a)^{-1}-(z-b)^{-1}|\le1/y$. On each diagonal physical channel the response difference is a sum of $k-1$ weight-$\epsilon$ transfers on each sign. Apply the triangle inequality and use the operator norm of this diagonal matrix. This proves \eqref{eq:weakbound}.
\end{proof}
At $\epsilon=10^{-3}$ and $\eta=1/4$, the rigorous upper bounds are $0.04$ and $0.048$. The distances at the 112 samples in Section~\ref{sec:compact} to the two-body response $G_0$ are approximately $0.0205348540$ and $0.0246420575$. Those sample values are floating-point evaluations, not certified infima over two-body models. Neither they nor \eqref{eq:weakbound} are lower separation bounds or experimental noise tolerances.

\begin{figure}[tb]
\centering
\IfFileExists{figures/weak_pole_distance_and_energy.pdf}{\includegraphics[width=\columnwidth]{weak_pole_distance_and_energy.pdf}}{}
\caption{Excluded targets approach the explicit two-body response $G_0$. (a) Dashed curves give the rigorous half-plane upper bounds \eqref{eq:weakbound} at $\eta=1/4$; solid curves give the numerical maximum distance to $G_0$ over the 112 points $z_\ell=-4+\ell/14+i/4$, $0\le\ell\le111$. Neither curve is a lower bound on distance to the two-body class. (b) The forced lower bounds $\mathcal E_k(\epsilon)$ on the ground energy relative to vacuum in \eqref{eq:weakenergy} remain positive, contradicting the two-body requirement $\mathcal E_k(\epsilon)\le0$. These are energies, not response errors. The endpoint labels use $\epsilon=10^{-3}$. Every plotted positive weight is exactly excluded. The point $\epsilon=0$ is not plotted: there the weak residues vanish and their ranks drop.}\label{fig:weak}
\end{figure}

As $\epsilon\downarrow0$, the energy expressions tend to $2.93$ and $9.44$, while the response upper bounds vanish. At $\epsilon=0$ the weak residues disappear and their ranks drop. Hence no target-uniform positive response margin follows from these order-one energy contradictions. A robustness theorem would need quantitative control of the data that determine rank and the relevant moments.

\section{Fixed-target separation}\label{sec:compact}
There is nevertheless positive, target-dependent separation for each fixed excluded response in a compact physical class. Define $\Qclass$ to consist of eight-mode two-body Hamiltonians preserving number and physical time reversal, with a unique charge-four full-Fock ground, gap at least $1/4$ and full width at most eight. Place the four pairs within a diameter-one cell; arbitrary within-cell couplings are allowed. Covariance need not be balanced throughout $\Qclass$. The model $H_0$ lies in this class.

\begin{proposition}[Finite observations of fixed targets]\label{prop:compact}
For either target in \eqref{eq:numericdata}, and more generally any excluded member of \eqref{eq:target},
\begin{equation}\label{eq:finiteobs}
\min_{H\in\Qclass}\max_{0\le\ell\le111}
\norm{G_{k,\epsilon}(z_\ell)-G_H(z_\ell)}_{\rm op}>0,
\quad z_\ell=-4+\frac\ell{14}+\frac i4.
\end{equation}
No numerical value of this minimum is asserted.
\end{proposition}
\begin{proof}
Fix the vacuum gauge $\alpha=0$. The vacuum is an eigenstate, so $E_0\in[-8,0]$ and every eigenvalue of $H$ lies in $[-8,8]$. The finite normal-ordered coefficient map is injective: the vacuum, one-particle and two-particle blocks recover $\alpha,h,V$ successively. Thus the coefficient vector is bounded. The symmetry and body-order restrictions are closed, and the uniform full-Fock gap prevents degeneracy or a ground-charge change in the limit. Hence $\Qclass$ is compact.

Each charge-three or charge-five sector has dimension 56 and Kramers degeneracy, so a response in $\Qclass$ has at most 28 poles on each sign. Each target has at most 56 poles in total. An entry of their difference therefore has a common denominator of degree at most 112 and numerator of degree at most 111. Agreement at all 112 distinct nonreal samples implies rational identity, contrary to Theorem~\ref{thm:rank}. The sample-response map is continuous, so the excluded sample vector has positive distance from its compact image.
\end{proof}

The time-reversal hypothesis is used for this pole count, not for the exact exclusion. The bound in \eqref{eq:finiteobs} can tend to zero along the weak-pole family, consistently with \eqref{eq:weakbound}. It supplies no common positive constant and no numerical threshold.

A separate dimension result gives abundance rather than a named witness. The physical target space contains regular local charts of dimensions 755 and, with $C=I/2$, 728. The response image of $\Qclass$ has Hausdorff dimension at most $28+406=434$. It follows that the excluded subset is relatively open, dense and of full intrinsic measure in these charts. Appendix~\ref{app:dimension} verifies regularity, sample immersion and compactness; counting raw spectral parameters alone would not suffice~\cite{QiRanard2019}. A particular floating-point chart sample is not certified excluded by this argument.

\section{Complete atomic stabilization}\label{sec:stable}
The fixed-mode condition changes when independently physical channels may be added. The following theorem distinguishes complete atomic realization from an auxiliary projected resolvent.

\begin{theorem}[Stable physical atomic realization]\label{thm:stable}
Let $g$ be finite-pole data of the form \eqref{eq:lehmann}, with positive normalized residues and $q=\tr C\in\Z$. For any $E_+,E_->0$, there is a sufficiently large multiple of eight $m$ such that
\begin{equation}\label{eq:stable}
g(z)\oplus b_m(z),\qquad
b_m(z)=\frac{I_m/2}{z-E_+}+\frac{I_m/2}{z+E_-},
\end{equation}
is the complete response of a unique-ground number-preserving atom. The kernel $b_m$ itself is the complete response of an independent unique-ground atom. Arbitrary finite body order is allowed. Conversely, adding independent unique-ground number-preserving atoms cannot repair noninteger $\tr C$ at a fixed cell.
\end{theorem}

The trace obstruction follows from definite charge. Integer trace alone does not ensure an unstabilized pure-state covariance: two fermions in four modes require paired natural occupations. This distinction is part of fermionic representability~\cite{Coleman1963,Smith1966}. The theorem pays explicitly for additional physical modes.

\begin{proof}
Diagonalize $C$. Its eigenvalue vector lies in the charge-$q$ hypersimplex, so it is a finite convex combination of occupation vectors of $q$-particle determinants $\ket{S_s}$. On eight label modes use
\begin{equation}\label{eq:code}
\begin{aligned}
\ket{0_L}&=(\ket{11110000}+\ket{00001111})/\sqrt2,\\
\ket{1_L}&=(\ket{11001100}+\ket{00110011})/\sqrt2.
\end{aligned}
\end{equation}
Every supporting string has charge four, and distinct strings have Hamming distance at least four. For the code projector $P$, therefore,
$P a_i^\dagger a_jP=\delta_{ij}P/2$.
Tensoring $L$ blocks provides $2^L$ labels of charge $4L$ on $m=8L$ modes, with the same one-body indistinguishability. This is standard error-detection logic~\cite{KnillLaflamme1997}, used here for a specified complete spectator response.

If the convex weights are $p_s$, the pure state
\begin{equation}\label{eq:purify}
\Psi=\sum_s\sqrt{p_s}\ket{S_s}\ket{s_L}
\end{equation}
has charge $Q=q+m/2$ and covariance $C\oplus I_m/2$. Orthogonal labels give the first block; the code identity gives the second, including coherences. Cross-family one-body terms change the separately fixed family charges and vanish. Rotate the first modes back to the original basis.

Stack row factors of all addition residues of \eqref{eq:stable} and of all \emph{transposed} removal residues. Their Grams equal those of the actual bright columns of $\Psi$. Equal-Gram maps give isometries of the bright spans. For sufficiently large $m$,
\begin{equation}\label{eq:capacity}
\binom{n+m}{Q\pm1}\ge\sum_a\rank R_a^\pm+m,
\end{equation}
since the left side grows exponentially and the right side only linearly. Extend the isometries to the whole factor-row spaces within the actual adjacent Fock sectors and assign their prescribed positive energies. Give $\Psi$ energy zero and every unused state in every charge sector a positive penalty. This gives precisely the complete response \eqref{eq:stable}.

Finally, use a single tensor label-code state as the ground of an independent $m$-mode atom. Give its complete adjacent sectors energies $E_+$ and $E_-$ and all other nonground states positive energy. Its covariance is $I_m/2$, so its complete response is $b_m$. The added kernel is thus independently physical, not merely onsite.
\end{proof}

The proof uses familiar purification and spectral-assignment ingredients~\cite{OnaEtAl2026,Deutsch2022,GramschPotthoff2015}. Its required bookkeeping is that no added canonical response is discarded, both adjacent capacities are met, and the chosen state wins against all Fock sectors. A physical time-reversal variant has an exact finite criterion: individually selfdual merged residues, even integer charge, and the two adjacent-sector rank capacities. Appendix~\ref{app:kramers} states and proves that analytic extension; covariance symmetry alone is insufficient.

\section{Compilation with growing resources}\label{sec:compiler}
Let $k\in\mathbb T^d$ for a fixed finite $d$, and let $dB_k(E)$ be a normalized positive $n\times n$ matrix spectral measure, with finite $n$, whose support lies in $[-W,-g]\cup[g,W]$, with $g>0$. Assume that integration against every continuous energy filter gives a continuous periodic function of $k$. Write $G_{\rm tar}(k,z)=\int(z-E)^{-1}dB_k(E)$.

\begin{theorem}[Complete finite-resolution compilation]\label{thm:compiler}
For every $\eta,\varepsilon>0$, there are a finite enlarged periodic cell and a finite-range number-preserving atomic-circuit Hamiltonian with complete response
\begin{equation}\label{eq:compiler}
\begin{aligned}
G_H(k,z)&=G_{\rm em}(k,z)\oplus g_A(z),\\
\sup_{k,\,\operatorname{Im}z\ge\eta}
\norm{G_{\rm em}(k,z)-G_{\rm tar}^{\rm fold}(k,z)}_{\rm op}&<\varepsilon.
\end{aligned}
\end{equation}
Here $g_A$ is exactly the complete response of an independently addable unique-ground atom. Cell size, mode count, circuit depth/range, atom diameter and finite interaction order may depend on target and accuracy. Approximation at $z=0$ can be required simultaneously by a separate error budget.
\end{theorem}

The constructive proof is given in Appendix~\ref{app:compiler}, including an explicit finite-circuit lemma and error ledger. Positive filtering makes finitely many fixed poles, a regularized square-root frame gives a null-homotopic Gaussian dilation, and a finite matching circuit approximates that frame uniformly. A small local mixing with filled or empty modes corrects the emitter's mean charge to an integer after cell enlargement. Physical charged flags remove the auxiliary intercell one-electron blocks without deleting any probes. Their complete onsite padding then has integer occupied trace; Theorem~\ref{thm:stable} turns it, together with an independent balanced spectator, into an independently atom-realizable response. The reference atom defining the circuit need not have the same spectrum as this comparison atom.

The Hamiltonian is defined by the actual finite circuit, not an ideal quasilocal exponential. Compatible finite-volume models are exactly unitarily equivalent to their atomic references. In infinite volume, the statement uses a finite-depth automorphism of the quasi-local CAR algebra and conjugated atomic dynamics. Pulled-back probes occupy a finite union of whole atoms. The resulting support bound depends on atomic diameter as well as circuit range; depth alone is not the full spatial resource.

The theorem concerns complete unperturbed one-electron data modulo independently atomic additions and the same folding. It does not match higher-point functions, currents or field derivatives. It does not preserve irrational filling exactly, provide efficient or fixed-resource synthesis, or give exact moving-pole equality for one fixed finite model. No universal conclusion about every conceivable phase diagnostic follows.

\begin{table*}[t]
\centering\small
\caption{Distinct models and their resources. A mode is a physical canonical fermion, never an unmeasured auxiliary.}\label{tab:resources}
\begin{tabularx}{\textwidth}{@{}p{0.20\textwidth}p{0.23\textwidth}X@{}}
\toprule
Statement or construction & Modes and state & Restrictions and freedoms \\
\midrule
Two-body exclusion & Exactly eight; charge four; $C=I_8/2$ & Complete response; full-Fock ground. Competitors need neither time reversal nor a coefficient bound. \\
Physical rational witnesses & Eight; all 256 Fock states & Body order at most eight. Minimum order lies between three and eight and is not determined. \\
Earlier product-ground lattice & Eight per microscopic site & Onsite charge-four cat stays fixed; particle-defect circuit; $G(0)=I/6-A/3$. \\
Tagged lattice example & Six per microscopic cell; 24 per matching cell & Four Gaussian plus two flag modes per cell; folded Gaussian matrix $16\times16$, original response $8\times8$; $G_c(0)=2A-I$. \\
Complete compiler & Growing physical mode count and cell & Label modes, depth, range, whole-atom diameter and body order may grow. The independent comparison atom need not share the circuit reference spectrum. \\
\bottomrule
\end{tabularx}
\end{table*}

\subsection{A complete Green-winding example}\label{sec:topology}
A concrete tagged construction uses six canonical modes \emph{per microscopic cell}: two original Gaussian modes, two Gaussian auxiliaries and two charged flag modes. Its $2\times2$ matching supercell therefore has 24 modes. This is distinct from both the earlier eight-mode product-ground lattice construction and the isolated eight-mode atoms in Section~\ref{sec:targets}.

Take
\begin{equation}\label{eq:qwz}
h(k)=\sin k_x\,\sigma_x+\sin k_y\,\sigma_y
+(-1+\cos k_x+\cos k_y)\sigma_z.
\end{equation}
In microscopic momentum $k$, the ideal original covariance is $A_*(k)=[I_2+\sin(0.2h(k))]/2$. In supercell momentum $q$, the actual Gaussian unitary $u(q)$ is $16\times16$ and the original covariance $A(q)$ is $8\times8$. Compare them with the \emph{same-folded} ideal $u_*^{\rm fold}(q)$ and $A_*^{\rm fold}(q)$. The actual 20-layer circuit gives $\norm{u-u_*^{\rm fold}}\le0.025$ uniformly, with original response
\begin{equation}\label{eq:tagG}
G_c(q,z)=\frac{A(q)}{z+1}+\frac{I_8-A(q)}{z-1},\qquad
G_c(q,0)=2A(q)-I_8.
\end{equation}
Its zero-frequency gap is at least $\sin(0.2)-0.05>0$. For the positive $G_c(0)$ projector $P(q)$, take the $(q_x,q_y)$ orientation and convention
\begin{equation}\label{eq:chern}
\operatorname{Ch}(P)=\frac{1}{2\pi i}\int\tr\bigl(P[\partial_{q_x}P,\partial_{q_y}P]\bigr)\,d^2q.
\end{equation}
This gives $+1$; folding does not multiply the total Chern number. We orient the Green winding so its nonsingular zero-frequency reduction equals \eqref{eq:chern}.

On each flag cell, the unique ground is $(\ket{10}+\ket{01})/\sqrt2$. If $N_a$ counts its Gaussian auxiliaries, the onsite tag is $Q=\exp(i\pi N_an_{f1})$. It replaces an auxiliary electron by $a(-1)^{n_{f1}}$, whose zero-mean local factor kills intercell auxiliary response. The flag electrons themselves remain measured. Their own intercell blocks vanish by separately conserved flag-cell charge. Appendix~\ref{app:tag} gives the onsite matrices and their analytic invertibility bounds: the auxiliary zero-frequency gap is at least $0.038$, and the flag determinant is positive. The complete Green matrix is nonsingular on the imaginary axis.

The imaginary-frequency homotopy of Wang and Zhang~\cite[Eqs.~(9)--(13)]{WangZhang2012}, and the topological-Hamiltonian formulation of Wang and Yan~\cite{WangYan2013}, yield complete Green winding $+1$. Wang and Zhang also assert a Hall identification in their Eq.~(7); we use their Green-matrix reduction without importing the additional equality to physical current response. Compressed-correlation topology is an established ingredient~\cite{FukuiHatsugai2014}; fixed atomic poles do not force their momentum-dependent residues to have trivial subbundles. Appendix~\ref{app:flux} defines the physical seam-twist coupling of every local term, including correlated charge transfer. The resulting smooth periodic ground section gives zero many-body Chern number and zero twist-averaged charge Hall conductance, with the usual gapped thermodynamic Hall limit also zero. This physical argument is independent of the Green homotopy.

The dressing mechanism has close precedents in electron-times-Ising constructions and exact gauge models~\cite{NandkishoreMetlitskiSenthil2012,BollmannSettySeifertKoenig2024}. Those settings are not being relabeled as atomic-circuit phases. Field-dependent corrections also explain why electromagnetic response contains information beyond the zero-field Green matrix~\cite{PeraltaGavenskySachdevGoldman2023}. The example illustrates the complete-probe bookkeeping; it is not the first Green/Hall disagreement or a conventional quadratic-current synthesis.

\section{Verification and remaining scope}\label{sec:verification}
The analytic proofs and the computational evidence have different roles. Exact finite arithmetic checks the trace elimination, target values and rank-defect constants. Deterministic full-Fock calculations reconstruct the two Householder Hamiltonians and $H_0$, check their physical canonical responses at the stated samples, and reproduce Fig.~\ref{fig:weak}. A standalone lattice script also reconstructs all five folded generators, the four Lie steps, onsite tag algebra, and the two distinct Green signs. Its sampled Chern and gap controls support implementation; the continuum bounds and physical twist proof are analytic. Floating-point checks prove neither an all-Hamiltonian exclusion nor a numerical minimum response distance.

A new Lean 4.35.0 development contains 34 theorems and two definitions in five proof modules, with a separate reimport/audit module and four deliberately invalid regression modules. Its clean build and declaration-wise audit are retained. It verifies scalar trace consequences \emph{given} the physical trace identities and bounds, exact finite target sums, rational contradictions, complex scalar weak-pole resolvent estimates, and countermodels to invalid strengthenings. The complex scalar estimate is proved, but its identification with the diagonal physical response and operator norm remains an analytic bridge.

An inherited development contains 32 theorems and four definitions or abbreviations concerning equal-Gram algebra, conditional capacity/parity statements, and a positive fixed-dictionary lower witness. Its source/signature receipts were inspected; it was not rebuilt in this manuscript pass or in the new extension. Algebraic complements do not constitute orthogonal Kramers completion, and supplied independent families do not constitute a derived physical spectral theorem. Neither development formalizes the CAR/Fock bridge, physical residue ranks, full-Fock realization, compactness, topology or the atomic-circuit compiler. The remaining physical formalization gap is material, not a theorem-count issue. Appendix~\ref{app:formal} maps the exact scope.

The unresolved scientific questions include a certified numerical positive distance to the bounded two-body class, a useful conditioning theorem, the minimum realizing body order between three and eight, and efficient fixed-resource compilation. Conventional quadratic-current models with general entangled circuit-trivial grounds are not settled. The physical time-reversal extension does not establish all symmetry classes or preserve arbitrary primitive-cell weak/crystalline indices under folding. The sharp positive-dictionary asymptotic and the earlier product-ground branch are preserved separately rather than presented as additional headline results.

\section*{Contributions and research transparency}
Mark Gladden directed the AbPh research program and publication objectives at EQP AI. OpenAI models contributed substantively to the mathematical development, literature comparison, code, formalization work, drafting and internal criticism represented in the retained research record. The present manuscript was assembled and checked with AI assistance. Internal AI criticism is not external human peer review, and cited authors did not participate in or endorse this work. The editable source and accompanying evidence package distinguish analytic arguments, numerical controls and actually accepted formal statements.

\appendix
\section{CAR and assumption controls}\label{app:car}
Extend the pair coefficient matrix in \eqref{eq:H} to an antisymmetric tensor $\widetilde V_{ij,kl}$ by the signs of the sorted pairs, and set it to zero on repeated pair indices. The contraction in \eqref{eq:Phi} is
\begin{equation}
K_{ij}=\sum_a\widetilde V_{ia,ja},\qquad \tr K=2\tr V.
\end{equation}
Equivalently,
\begin{equation}
H_2=\tfrac14\sum_{ijkl}\widetilde V_{ij,kl}c_i^\dagger c_j^\dagger c_lc_k.
\end{equation}
This fixes the factor in the trace identity.

For a number-preserving normal-ordered $k$-body monomial $O_k$, moving $c_i$ through its creators and summing gives
\begin{equation}\label{eq:normal}
\sum_i c_i^\dagger O_k c_i=(N-k)O_k.
\end{equation}
For the other ordering, the same CAR moves give, for one- and two-body terms in eight modes,
\begin{align}
\sum_i c_i H_1c_i^\dagger&=(7-N)H_1+hI,\\
\sum_i c_i H_2c_i^\dagger&=(6-N)H_2+d\Gamma(K).
\end{align}
Adding \eqref{eq:normal} proves \eqref{eq:Phi}, with scalar part $8\alpha I$. These are linear identities on the complete operator algebra, valid also for complex Hermitian coefficients; no assumption of real matrix elements is involved. Determinant counting gives the general sector trace
\begin{equation}
\Tr_j(H-E_0)=\binom7{j-1}h+\binom6{j-2}v-\binom8j e,
\end{equation}
with out-of-range binomials zero. This also yields the vacuum and full-state energies used in Theorem~\ref{thm:rank}.

The absolute moment follows directly by inserting the complete spectral projectors in the two adjacent sectors:
\begin{equation}
S=\sum_i\langle c_i(H-E_0)c_i^\dagger
+c_i^\dagger(H-E_0)c_i\rangle.
\end{equation}
The total zeroth spectral weight is eight, not the number of occupied modes. For general covariance the balanced formula acquires
\begin{equation}\label{eq:covcorrection}
\begin{aligned}
D_C&=\tr[(2h_{\rm mat}+K)(C-I/2)],\\
S&=2h+v-4e+D_C,\\
56e&=9t_5+5t_3-210S+210D_C.
\end{aligned}
\end{equation}
For a diagonal one-body model with four levels $-1$ and four $+1$, $e=-4$, $t_3=t_5=224$ and $S=8$. The uncorrected expression would give 26. Here $D_C=-8$, restoring $e=-4$. Thus an arbitrary nearby unbalanced response cannot be inserted into the balanced identity without controlling this correction and its coefficients.

Full-Fock stability is independently necessary. Starting from \eqref{eq:H0}, consider $H_{\rm meta}=H_0-(N-4)^2/4$. This is still two-body. The charge-four state has energy $-1$ and adjacent visible pole magnitudes $0.75,0.76,0.77,0.78$, all positive. But vacuum and full occupation have energy $-4$. The state is not a full-Fock ground. Positive measured poles alone therefore do not justify $e\le0$ or the all-charge theorem.

There is also a dark-state control in $H_0$ itself. Its full adjacent traces are $t_3=t_5=589/5=117.8$, whereas its visible rank-weighted traces are only $L_+=L_-=203/25=8.12$. The actual $e=-1$ follows from full traces and $S=203/25$. Replacing full traces by visible ones would give $-28.42$. The rank-defect inequality allows this model; the false visible-trace equality does not.

\section{Physical construction and data}\label{app:physical}
The determinant order in the finite controls is the integer bit mask of the occupied modes, with creators ordered increasingly. For time reversal, replace each creator by its paired transformed creator and re-sort with the fermionic sign. In an odd sector no determinant is fixed up to sign: a set invariant under the pair exchange would consist entirely of complete pairs and have even cardinality. Consequently the charge-three and charge-five bases decompose into 28 signed Kramers pairs exactly.

The eight bright determinants of \eqref{eq:cat} are used first. Unused pairs are selected by the least unused occupation mask. If $Q_a$ is the isometry whose columns are the selected $k$ pairs for channel $a$, then
\begin{equation}
W_a=Q_a(O\otimes I_2),\qquad
Oe_0=v,\qquad e_0^{\mathrm T}O=v^{\mathrm T}.
\end{equation}
Both row and column identities matter. The bright vector amplitude $1/\sqrt2$ converts $v_t=\sqrt{2w_t}$ to the required $\sqrt{w_t}$. Real $O$ commutes with the pair antiunitary. The unoccupied complement is assigned energy two, which proves the full-Fock ground ordering, not just the positivity of visible excitations.

For the direct $H_k$, addition and removal use separate sector images. The complete response is exactly
\begin{equation}
A^\dagger(z-H_5)^{-1}A+
\bigl[B^\dagger(z+H_3)^{-1}B\bigr]^{\mathrm T}.
\end{equation}
Its residues are \eqref{eq:target}. The real witness happens to be insensitive to conjugating a real matrix; this does not remove the transpose required for general complex data.

The finite data can be recomputed without diagonalizing a lattice. Exact rational summation gives
\begin{equation}
\begin{aligned}
S_6(\epsilon)&=203/25+(848/5)\epsilon,\\
S_7(\epsilon)&=203/25+(5136/25)\epsilon,
\end{aligned}
\end{equation}
which yields \eqref{eq:weakenergy}. Rank remains 48 or 56 per sign at every positive weight. No conclusion about realizability of the variants $k=1,\ldots,5$ follows from their failure to violate this particular condition.

The accompanying deterministic script generates the canonical matrices, signed time reversal, Householder witnesses, $H_0$, exact rational tables and the 112 complete response samples. It also regenerates the vector figure, with analytic upper curves and separately labeled sampled distances to $H_0$. The fresh tests check CAR, number and time-reversal symmetry, spectrum, complete covariance, normalization and sample response errors. They do not search the two-body parameter space or certify an optimum. Fresh independent controls also check all 849 scalar/one-/two-body matrix units, a complex removal-transpose example, and exact tangent dimensions. Historical suites remain separately preserved; these computations are not formal physical proofs.

\section{Target charts and immersion}\label{app:dimension}
Selfdual Hermitian $8\times8$ matrices identify with quaternionic Hermitian $4\times4$ matrices, a real vector space of dimension 28. A positive complex-rank-two selfdual residue is quaternionic rank one, $vv^\dagger$ for $v\in\mathbb H^4\setminus\{0\}$. The fiber is right multiplication by a unit quaternion, with dimension three. Each such residue therefore has real dimension $16-3=13$.

Take 28 ordered poles on each sign, with positive magnitudes in $(1,2)$, and one such residue per pole. The unconstrained dimension is $56(13+1)=784$. At a reference point, take seven copies of $P_a/14$ for each $a$ on each sign. Each signed residue sum is $I/2$. A tangent at a residue supported on pair $a$ contains its diagonal quaternionic coordinate and four real coordinates toward every other pair. Summing these tangents spans the 28-dimensional selfdual Hermitian space. The normalization differential is therefore surjective. Varying a minus diagonal tangent and subtracting it from the plus side preserves normalization while changing occupied trace, so the extra charge-four condition is independent. The implicit-function theorem gives a local chart of dimension $784-29=755$.

If each signed sum is fixed separately to $I/2$, the two normalization differentials have independent rank 28, giving dimension $784-56=728$. Shrink the neighborhoods so that poles remain distinct and in $(1,2)$ and every residue stays nonzero of rank two. The finite Kramers criterion in Appendix~\ref{app:kramers} realizes the full chart with charge four and capacities 56 on each sign. The balanced chart can use the fixed cat \eqref{eq:cat}. Assign all other excited states energy $3/2$; the gap exceeds one and width is less than two. The body-order ceiling is eight.

At 112 distinct nonreal samples, rational equality is injective as in Proposition~\ref{prop:compact}. For an infinitesimal variation,
\begin{equation}
\delta G(z)=\sum_j\left(\frac{\delta R_j}{z-\lambda_j}
+\frac{R_j\delta\lambda_j}{(z-\lambda_j)^2}\right).
\end{equation}
A common denominator has degree at most 112 and its numerator degree at most 111. Vanishing at all samples implies the derivative is identically zero. Distinct-pole principal parts then give $R_j\delta\lambda_j=0$, hence $\delta\lambda_j=0$ and $\delta R_j=0$. The sample map is an immersion and locally an embedding of either chart.

For comparison Hamiltonians, the one-particle coefficient space has quaternionic Hermitian dimension 28. On $\bigwedge^2\C^8$, physical time reversal squares to $+1$; a time-reversal-real orthonormal basis makes invariant Hermitian coefficients real symmetric $28\times28$ matrices, of dimension $28\cdot29/2=406$. Fixing the scalar gauge leaves 434 parameters. No energy-scale quotient is taken. The isolated ground projector and ground energy are locally analytic in these parameters, and the charged resolvents are analytic at the sample points even when excited levels cross. Thus the response map is locally Lipschitz, with image Hausdorff dimension at most 434.

Intersecting this image with either embedded target chart gives intrinsic measure zero and empty interior. Compactness of $\Qclass$ makes its image closed, so the complement is relatively open and dense. Compactness is essential: dimension counting by itself does not exclude a dense noncompact image. The argument concerns isolated atoms, not eight modes per cell on an infinite lattice, and does not identify an arbitrary saved numerical chart sample.

\section{Physical Kramers realization}\label{app:kramers}
Let $n=2r$ physical modes carry the real matrix $J$ with blocks $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and physical $\Theta^2=(-1)^N$. A Hermitian residue is selfdual when $R=J\overline R J^\dagger$. Assume this separately for each merged residue in \eqref{eq:lehmann}, not just for $C$. Put $s_\pm=\sum\rank R_a^\pm$.

\begin{theorem}[Finite symmetric atomic criterion]\label{thm:kramers}
Such finite positive normalized data are the complete response of a unique-ground number- and time-reversal-invariant $n$-mode atom if and only if
\begin{equation}\label{eq:kramers}
q=\tr C\in2\Z,\qquad
s_+\le\binom n{q+1},\qquad s_-\le\binom n{q-1}.
\end{equation}
Out-of-range binomials are zero. Arbitrary finite body order is allowed.
\end{theorem}
\begin{proof}
Uniqueness and number symmetry give definite charge; odd charge would have Kramers degeneracy. Residue ranks cannot exceed their distinct charged eigenspace dimensions, proving necessity.

For sufficiency, diagonalize the selfdual $C$ in an orthonormal Kramers basis, with occupations $\lambda_1,\lambda_1,\ldots,\lambda_r,\lambda_r$. Their half trace is the integer $p=q/2$. Express $\lambda$ as a convex combination of $p$-element occupation subsets. The pure superposition of the associated complete-pair determinants, with square-root weights, is time-reversal invariant and has covariance $C$. Different paired determinants cannot be connected by a one-body operator. This is the classical paired-occupation construction credited to Smith~\cite{Smith1966}; the proof is included rather than relying on unavailable full-text details.

Factor addition residues and transposed removal residues into Kramers-paired rows $F_\pm$. Their Grams equal $I-C$ and $C^{\mathrm T}$, the Grams of the actual charged bright maps. The equal-Gram map is well defined on the range even when the Gram has a kernel. In the fixed real-$J$ convention it intertwines the square-minus-one antiunitaries. Its image and orthogonal complement are antiunitary invariant. Repeatedly choose a unit vector and its orthogonal Kramers partner in each complement. The capacity conditions \eqref{eq:kramers} let these pairs complete the bright-span isometry to an embedding $W_\pm$ of the \emph{entire} spectral row space.

Assign the prescribed positive row energies on $W_\pm$ and a positive scalar on their orthogonal complements. Assign the constructed ground zero and every remaining Fock state a positive penalty. Each block preserves number and time reversal, and the complete Lehmann response is the specified data. Spectral rows outside the bright span have not been deleted during completion.
\end{proof}

The endpoint and rank-deficient cases require no inverse of $C$ on its kernel. At $q=0$, for example, normalization forces $s_+\ge n$, while capacity gives $s_+\le n$. The square row factor is unitary, so the surviving residues form a projection-valued measure, as required for a vacuum atom.

Appending independently symmetric four-mode paired-cat atoms adds even charge and covariance $I/2$. Their complete balanced kernels are independently atomic. The adjacent binomial capacities eventually exceed the required ranks, so stable symmetric realization is possible exactly when the original occupied trace is even. Odd trace cannot be repaired by independent unique symmetric atoms. Four-mode blocks suffice generally; they are not a universal minimum. A filled two-mode pair resolves certain special endpoint obstructions.

At complex frequency, the symmetry reads
\begin{equation}
g(z)=J\overline{g(\overline z)}J^\dagger.
\end{equation}
Antiunitarity conjugates the frequency argument. Replacing $\overline z$ by $z$ is false even for a scalar resolvent. For removal, transposition of the selfdual residues remains necessary in the Gram factors. These statements are analytic; the inherited Lean complement lemmas do not prove the orthogonal Kramers completion used above.

\section{Finite-resolution construction}\label{app:compiler}
We describe each operation and its cost to make the resource quantifiers in Theorem~\ref{thm:compiler} explicit.

\subsection{Positive spectral filtering}
Choose continuous positive energy filters forming a partition of unity, separately on each gapped half of the spectrum. If their support radius is $\delta$ and centers are $e_\ell$, set $R_\ell(k)=\int\phi_\ell(E)dB_k(E)$. Positivity and normalization are preserved. Resolvent differences, integrated against the normalized positive measure, give errors at most $\delta/\eta^2$ in \eqref{eq:metric} and $\delta/g^2$ at zero. The normalized positive integration map is contractive on scalar functions. Replace residues by $(1-\alpha)R_\ell+\alpha p_\ell I$, where $p_\ell>0$ sum to one. This makes them positive definite at additional costs at most $2\alpha/\eta$ and $2\alpha/g$.

\subsection{Isometric smoothing and an actual finite circuit}\label{app:finitecircuit}
Write $R_\ell^\alpha=(1-\alpha)R_\ell+\alpha p_\ell I$ after regularization. On the compact fixed torus, convolve these matrices with a smooth nonnegative periodic kernel $\chi_\zeta$ of integral one. Then
\begin{equation}
\widetilde R_\ell=\chi_\zeta*R_\ell^\alpha\succeq\alpha p_\ell I,
\qquad \sum_\ell\widetilde R_\ell=I.
\end{equation}
Convolution converges uniformly as $\zeta\to0$. It smooths residues, not an unconstrained frame. In particular,
\begin{equation}
\widetilde T_s=\operatorname{col}\left(
\sqrt{(1-s)p_\ell I+s\widetilde R_\ell}\right),\quad 0\le s\le1,
\end{equation}
is an exact smooth isometry, with the initial constant frame $T_0=\operatorname{col}(\sqrt{p_\ell}I)$ unchanged. The unsmoothed version $T_s$ is continuous in $k$ and differentiable in $s$. The positive lower bound makes the square roots and their $s$ derivatives uniformly continuous functions of the residues. For example, the derivative of the $\ell$th block is
$\tfrac12(R_\ell^\alpha-p_\ell I)[(1-s)p_\ell I+sR_\ell^\alpha]^{-1/2}$.

For either exact frame define
\begin{equation}\label{eq:framegenerator}
\begin{split}
A_s={}&(\partial_sT_s)T_s^\dagger-T_s(\partial_sT_s^\dagger)\\
&-T_s(T_s^\dagger\partial_sT_s)T_s^\dagger.
\end{split}
\end{equation}
Differentiating $T_s^\dagger T_s=I$ proves $A_s^\dagger=-A_s$ and $A_sT_s=\partial_sT_s$. Thus the solution of $\partial_sU_s=A_sU_s$, $U_0=I$, satisfies $U_sT_0=T_s$. The smoothed solution obeys the same identities exactly. Duhamel's estimate gives
\begin{equation}
\sup_k\norm{\widetilde U_1-U_1}
\le\sup_{k,s}\norm{\widetilde A_s-A_s}=:\rho_{\rm sm}\longrightarrow0.
\end{equation}
This charges smoothing to a unitary error while preserving the initial frame and the CAR exactly.

\begin{lemma}[Finite matching approximation]\label{lem:matching}
For a smooth anti-Hermitian finite-matrix generator on $[0,1]\times\mathbb T^d$, its parameter evolution can be approximated to any positive uniform one-particle error by a finite-depth circuit of finite-range charge-preserving Gaussian gates, after finite periodic cell enlargement.
\end{lemma}
\begin{proof}
Uniformly approximate the generator by a finite Fourier polynomial $B_s(k)$, uniformly also in $s$. Replacing a polynomial by $(B-B^\dagger)/2$ preserves the error bound and makes it anti-Hermitian. Let the generator error be $\rho_{\rm F}$. Uniform continuity permits a partition into $J$ equal intervals, freezing $B_s$ at each left endpoint with error at most $\rho_{\rm t}$. The two corresponding evolution errors are at most $\rho_{\rm F}$ and $\rho_{\rm t}$ by Duhamel's estimate over total parameter length one.

A finite Fourier polynomial is a finite-range one-particle matrix on the lattice. Separate onsite blocks and each finite-displacement hopping block with its adjoint. The resulting finite-degree bond graph has a finite periodic edge coloring after enlargement: first distinguish displacements and orbital types, then distinguish starting sites modulo an integer greater than twice the largest displacement. Each color is a disjoint matching. Thus each frozen generator is a finite sum $\sum_{j=1}^M B_{a,j}$, with each summand anti-Hermitian and supported on one onsite layer or matching. The matrices have uniformly bounded norms; folding preserves the operator norm supremum of the original translation-invariant sum.

For $h=1/J$, the unitary Lie-product estimate is
\begin{equation}
\left\|e^{h\sum_j B_{a,j}}-\prod_j e^{hB_{a,j}}\right\|
\le\frac{h^2}{2}\sum_{j<l}\norm{[B_{a,j},B_{a,l}]}.
\end{equation}
Each factor is a layer of exact finite Gaussian rotations. With $C_* =\sup_a\sum_{j<l}\norm{[B_{a,j},B_{a,l}]}<\infty$, telescoping the $J$ unitary slices costs at most $C_*/(2J)=:\rho_{\rm p}$. Take $J$ large enough for both time continuity and this bound. All estimates are uniform in folded momentum, hence independent of finite lattice volume. The final product is exactly unitary and charge preserving; only its approximation error tends to zero.
\end{proof}

Choose a constant unitary $C_0$ whose first $n$ columns are $T_0$. If $E$ selects the first $n$ coordinates, then $E^\dagger(U_1C_0)^\dagger=T_1^\dagger$ gives the ideal physical rows. Their compression of $D=\diag(e_\ell I_n)$ gives the regularized residue sum. Use the adjoint of the approximating circuit, including the constant onsite completion, to obtain the actual circuit $V$. With
\begin{equation}\label{eq:rhobudget}
\rho=\rho_{\rm sm}+\rho_{\rm F}+\rho_{\rm t}+\rho_{\rm p},
\end{equation}
its unitary error is at most $\rho$. Resolvent compression then costs at most $2\rho/\eta$, or $2\rho/g$ at zero. No global eigenbasis of any residue eigenbundle was assumed. Define $H_e=V H_{e,\rm at}V^\dagger$ using this \emph{actual} circuit. Its full many-body spectrum and gap are exactly atomic; no extensive many-body product-formula estimate is needed.

\subsection{Exact mean-charge correction}
Take a further common cell with $N$ emitter modes and exact total mean emitter charge $\nu$. Mix each emitter with a local filled or empty flat partner. If $\nu\le N/2$, mix with filled partners to reach $q=\lceil\nu\rceil$ using $s=(q-\nu)/(N-\nu)$. If $\nu>N/2$, mix with empty partners to reach $q=\lfloor\nu\rfloor$ using $s=(\nu-q)/\nu$. At an interior integer use $s=0$; at $\nu=0,N$, choose the neighboring interior integer. For sufficiently large $N$,
\begin{equation}
0\le s\le2/N,\qquad G_c'=(1-s)G_c+sg_{\rm flat}I,
\end{equation}
with costs at most $4/(N\eta)$ and $4/(Ng)$ at zero. The common-cell mean charge is now \emph{exactly} an integer. Individual microscopic cell charges need not be sharp. The small error and cell enlargement are the explicit price of correcting a fractional or irrational filling.

\subsection{Complete physical tagging}
At each tag cell use two canonical flag modes with a charge-one bonding ground. Let $F=(-1)^{n_{f1}}$ and give the antibonding flag state energy $\Omega>0$, the empty flag state $E_0^{f}>0$, and the full flag state $E_2^{f}>0$. Then $\langle F\rangle=0$, and independent flag cells have zero cross correlator. For $Q=\prod_x\exp(i\pi N_{a,x}n_{f1,x})$,
\begin{equation}
\begin{aligned}
Q^\dagger a_xQ&=a_xF_x,\qquad Q^\dagger f_{2,x}Q=f_{2,x},\\
Q^\dagger f_{1,x}Q&=f_{1,x}(-1)^{N_{a,x}}.
\end{aligned}
\end{equation}
Original modes are unchanged. Single flag-parity factors kill original/auxiliary cross blocks; the zero intercell flag correlator kills auxiliary intercell blocks. Flag-cell charge is separately conserved, killing flag response between different cells and flag/other-family blocks. The only nonzero extra blocks are onsite auxiliary and flag responses, in both Lehmann orderings. All flag electrons are physical measured modes.

Pulling a local canonical operator through a finite-depth circuit leaves finite support on a union of whole reference atoms. Their finite spectra imply finitely many poles. The full onsite padding $g_{\rm pad}$ is therefore a finite-pole positive normalized kernel. Its occupied trace equals total mean common-cell charge minus the corrected emitter charge and is an integer. The total reference charge is integral; no assertion of sharp microscopic charges is required.

Apply Theorem~\ref{thm:stable} to $g_{\rm pad}$ and append the independent balanced atom $b_m$ to the actual lattice Hamiltonian. Then $g_A=g_{\rm pad}\oplus b_m$ is independently atom-realizable, exactly. No original block changes in this step. For clarity, before any optional chemical shift the complete error ledger is
\begin{equation}\label{eq:errorledger}
\begin{aligned}
E_\eta&\le\delta/\eta^2+2\alpha/\eta+2\rho/\eta+4/(N\eta),\\
E_0&\le\delta/g^2+2\alpha/g+2\rho/g+4/(Ng).
\end{aligned}
\end{equation}
Choose $\delta$, then $\alpha$, then the four positive budgets in \eqref{eq:rhobudget}, and finally $N$, so each displayed total is strictly below its requested tolerance. For each fixed choice the matrices, Fourier support, matching cell and circuit depth are finite. Tagging and independent atomic stabilization add no original-block error. This is an existence construction, not a resource-efficiency bound.

\subsection{Zeros, support, and symmetry boundaries}
If zero-frequency topology is desired, the target must have a uniform $G_{\rm tar}(0)$ gap and the separate zero-frequency budget must lie below it. On a pole-free chemical-potential interval an onsite normalized kernel obeys
\begin{equation}
\partial_\mu g_{\rm pad}(\mu)
=-\sum_j\frac{R_j}{(\mu-\lambda_j)^2}\prec0.
\end{equation}
Each ordered eigenvalue is strictly decreasing and crosses zero at most once. Choose an arbitrarily small shift avoiding the finite forbidden set, within an interval that preserves the ground in \emph{every} charge sector of every reference, spectator and comparison atom. Such an interval exists for finite unique-ground atoms by minimizing excitation energy divided by nonzero charge change. A visible one-electron pole gap alone is insufficient. The response cost receives its own budget: at most $|\mu|/\eta^2$ away from the real axis and $|\mu|/[g(g-|\mu|)]$ at zero for $|\mu|<g$, using the emitter pole gap before the shift. Unequal $E_+,E_-$ make the balanced spectator invertible at zero.

If a pulled-back probe reaches distance $\ell$ beyond its location and the atomic diameter is $a_{\rm at}$, a safe microscopic response radius is $2\ell+a_{\rm at}$. A depth-zero dimer already shows why $a_{\rm at}$ cannot be dropped. Folded pole dictionaries are unions over all relevant whole-atom supports, not the dictionary of one arbitrarily small cone. These are existence/resource statements, not optimal complexity bounds.

For targets satisfying $dB_{-k}(E)=J\overline{dB_k(E)}J^\dagger$ in a fixed physical Kramers basis, a physical time-reversal-equivariant version uses the criterion in Appendix~\ref{app:kramers}, four-mode even-charge flags and even-filling adjustment. The latter can be paid at cost $8/(N\eta)$. Use an even convolution kernel, equivariant Fourier averaging and complete Kramers-paired bond blocks in the matching decomposition. The frame must be oriented by its adjoint as above. The real-space anti-Hermitian preparation generator is time-reversal even, so its exponential commutes with time reversal; the corresponding Hermitian generator is time-reversal odd. Gatewise symmetric preparation is not a claim of time-reversal-even real-time driving. This construction establishes a symmetry-compatible response existence statement, not an explicit strong-AII invariant or a claim about all weak/crystalline indices after cell folding.

\section{Tagged response and analytic gaps}\label{app:tag}
\subsection{The folded five-layer circuit}\label{app:latticecircuit}
For \eqref{eq:qwz}, $1\le|h(k)|\le3$. Order the four microscopic sublattices as $s=(0,0),(1,0),(0,1),(1,1)$; within each use $(c_1,c_2,a_1,a_2)$. The resulting Gaussian space has dimension 16. Let $\tau_y$ act on the $c/a$ label and $\sigma_j$ on the internal pair. Define
\begin{equation}\label{eq:latticegenerators}
\begin{aligned}
L&=I_4\otimes(\pi\tau_y\otimes I_2/4),\\
K_0&=I_4\otimes(0.1\tau_y\otimes\sigma_z),\\
T_x&=-0.05\tau_y\otimes(\sigma_z-i\sigma_x),\\
T_y&=-0.05\tau_y\otimes(\sigma_z-i\sigma_y).
\end{aligned}
\end{equation}
For direction $d=x,y$ and parity $p=0,1$, the only nonzero $4\times4$ blocks of the Hermitian matching generator $K_{d,p}(q)$ are
\begin{equation}\label{eq:matchingblocks}
[K_{d,p}(q)]_{s,t}=e^{ipq_d}T_d,\quad
[K_{d,p}(q)]_{t,s}=e^{-ipq_d}T_d^\dagger,
\end{equation}
where $s_d=p$, $t_d=1-p$, and the other coordinate agrees. Thus the parity-one forward seam block carries $e^{iq_d}$; this fixes the Bloch convention. With $m=4$, the step and circuit are
\begin{equation}\label{eq:explicitcircuit}
\begin{split}
S_m={}&e^{-iK_{y,1}/m}e^{-iK_{y,0}/m}
 e^{-iK_{x,1}/m}e^{-iK_{x,0}/m}\\
&\hspace{2em}\times e^{-i(L+K_0)/m},\qquad u=S_m^m.
\end{split}
\end{equation}
The rightmost factor acts first. This is five layers per step, hence 20 Gaussian layers. The initial occupied projector is
\begin{equation}
P_0=I_4\otimes\diag(1,1,0,0),\qquad P_u=uP_0u^\dagger.
\end{equation}
Let $E_c$ select internal indices 0 and 1 at every sublattice. Then $A=E_c^\dagger P_uE_c$ is the $8\times8$ original covariance. The two auxiliary modes at each sublattice have onsite covariance $B_s$, obtained by averaging the corresponding $2\times2$ diagonal block of $P_u(q)$ over the normalized supercell Brillouin torus. Two additional flag modes per sublattice make the full physical matching cell 24-dimensional at the one-particle level; they are not part of the Gaussian matrix $u$.

The sum $L+K_0+K_{x,0}+K_{x,1}+K_{y,0}+K_{y,1}$ is the same-folded generator of the microscopic ideal unitary
$u_* =\exp[-i\tau_y\otimes(\pi I_2/4-0.1h)]$.
Each of its five small pieces has norm at most $0.1$, while $L$ commutes with every piece. Thus each of the ten small-piece commutators has norm at most $2(0.1)^2$. The unitary Lie bound, including the $m$-step telescoping, gives
\begin{equation}\label{eq:latticeuniform}
\norm{u-u_*^{\rm fold}}\le\frac{10\cdot2(0.1)^2}{2m}
=0.025.
\end{equation}
For equal-rank projectors, $\norm{P_u-P_*}$ is the larger cross-projection norm; each cross projection is bounded by $\norm{u-u_*^{\rm fold}}$. Hence $\norm{P_u-P_*}\le0.025$, and \eqref{eq:tagG} has gap at least $\sin(0.2)-0.05$. These are uniform analytic bounds, not momentum-grid extrapolations.

The standalone lattice script documented in the editable package reconstructs \eqref{eq:latticegenerators}--\eqref{eq:explicitcircuit}, the tag identities in the full 64-state local Fock space, and sampled covariance, gap and Chern controls. It uses no historical data or canonical modules. At both $21\times21$ and $41\times41$ grids it obtains $+1$ for the tagged positive-$G_c(0)$ bundle and $-1$ for the distinct older formula $I/6-A/3$. The Gaussian occupied bundle has zero Chern number. These mesh results are implementation checks; stability between grid points follows from \eqref{eq:latticeuniform}, and the physical Hall claim follows from Appendix~\ref{app:flux}, not either grid result.

\subsection{Onsite padding and zero-frequency gaps}
Choose flag parameters $\Omega=2$, $E_0^f=1$, $E_2^f=100$. If $B$ is the onsite auxiliary covariance, the auxiliary zero-frequency block is
\begin{equation}
g_a(0)=\frac{2B-I}{3}.
\end{equation}
At the ideal target, $B-I/2=-\langle\sin(0.2h)\rangle_k/2$. Since $\langle h\rangle=-\sigma_z$ and $\norm{\sin(0.2h)-0.2h}\le0.036$, its distance from $I/2$ is at least $0.082$. The circuit error leaves an auxiliary Green gap of at least $2(0.082-0.025)/3=0.038$.

Let $b_1,b_2$ be the eigenvalues of $B$ and set
\begin{equation}
\begin{aligned}
p&=(1-2b_1)(1-2b_2),\quad w_0=p^2,\\
w_4&=16b_1(1-b_1)b_2(1-b_2),\quad w_2=1-w_0-w_4.
\end{aligned}
\end{equation}
The local auxiliary parity creates zero, one or two particle-hole pairs in the flat Gaussian spectrum, with these nonnegative weights. The complete flag block is
\begin{equation}\label{eq:flag}
\begin{aligned}
{}[g_f(0)]_{11}&=\tfrac12\sum_{j=0}^2w_{2j}
\left(\frac1{1+2j}-\frac1{100+2j}\right),\\
[g_f(0)]_{22}&=\tfrac12(1-1/100),\\
[g_f(0)]_{12}&=\tfrac p2(1+1/100).
\end{aligned}
\end{equation}
The bound $\norm{B-I/2}\le\sin(0.6)/2+0.025<0.30733$ gives $|p|<0.378$. Thus the first diagonal entry exceeds $49.5/(5\cdot104)>0.09519$, the second is $0.495$, and the off-diagonal magnitude is less than $0.191$. The determinant is positive. All extra blocks are momentum independent and cannot hide a compensating momentum-dependent Chern texture.

For nonzero imaginary frequency, the imaginary part of every normalized positive spectral matrix is strictly definite, so there are no zeros. At zero the bounds above ensure invertibility. The nonsingular homotopy to $[i\omega+G(0,k)^{-1}]^{-1}$ is the established reduction to the zero-frequency bundle~\cite{WangZhang2012,WangYan2013}. It is used only for the Green index. The separately defined physical Hall response is evaluated below using the full boundary-flux family.

The older eight-mode-per-site product-ground route is a different model. It fixes a charge-four onsite cat and rotates particle-defect channels while leaving hole channels unchanged; its displayed zero-frequency matrix is $I/6-A/3$, and its ideal form is $-\sin(0.2h)/6$. Those formulas must not be inserted into the six-mode tagged construction, whose ideal form is $\sin(0.2h)$. Neither lattice model is the isolated eight-mode atom in Section~\ref{sec:targets}. Their distinct mechanisms and resources are preserved in the source record.

\subsection{Physical boundary flux and Hall response}\label{app:flux}
Fix one Hamiltonian $H=UH_{\rm at}U^\dagger$, where $H_{\rm at}=\sum_Ah_A$ consists of disjoint whole atoms. Every atom preserves its charge and has a unique ground $\Omega_A$ and a positive full-Fock gap. Each circuit gate $u_S$ preserves the charge on its support: $[u_S,N_S]=0$. This gatewise condition holds for the Gaussian rotations and onsite tags used here; global number conservation alone is not substituted for it.

Let $a_j$ and $r_j$ bound coordinate diameters of atoms and gates, and let the depth be $D$, for $j=x,y$. Choose torus lengths $L_j$ that are multiples of the common atom/circuit periods and satisfy the sufficient bound
\begin{equation}
L_j>2(a_j+2Dr_j).
\end{equation}
Every whole atom and its complete circuit light cone then fit in a nonwinding lifted patch. Fix this Hamiltonian and all its resources before taking the thermodynamic limit.

Here is the physical flat-flux coupling, including higher-body charge transfer. In a local patch $S$, lift each mode $\alpha$ from its torus representative $\bar x_\alpha$ to $x_\alpha=\bar x_\alpha+(L_xm_{\alpha x},L_ym_{\alpha y})$, with $m_\alpha\in\Z^2$. Define
\begin{equation}\label{eq:seamgauge}
\begin{aligned}
D_S(\theta)&=\exp\!\left(i\sum_{\alpha\in S}(\theta\cdot m_\alpha)n_\alpha\right),\\
\mathcal T_\theta(O)&=D_S(\theta)OD_S(\theta)^\dagger.
\end{aligned}
\end{equation}
A number-preserving monomial acquires $e^{i\theta\cdot w}$, with integer transfer
\begin{equation}
w=\sum_{\text{creators }\alpha}m_\alpha-
\sum_{\text{annihilators }\beta}m_\beta\in\Z^2.
\end{equation}
The component $w_j$ counts signed charge transferred across seam $j$, also for simultaneous or occupation-dependent transfers. Translating a patch lift by a whole period changes no phase because the operator preserves charge. This is flat Peierls coupling with the specified holonomies. Every local factor is smooth and $2\pi$-periodic in both angles.

Gauging is multiplicative in a common nonwinding patch. Apply it successively within each atom's circuit light cone; outside gates cancel. Thus the physical twist of each conjugated local interaction obeys
\begin{equation}
\mathcal T_\theta(Uh_AU^\dagger)
=U(\theta)\mathcal T_\theta(h_A)U(\theta)^\dagger,
\end{equation}
where $U(\theta)$ is the product of individually gauged gates. Summing gives
\begin{equation}\label{eq:physicaltwist}
H(\theta)=U(\theta)H_{\rm at}(\theta)U(\theta)^\dagger.
\end{equation}
No global gauging automorphism of the torus algebra is assumed; multiplicativity is used only on these patches.

Atoms intersecting a seam are also harmless. With a fixed fermionic ordering,
\begin{equation}
\begin{aligned}
\Omega_{\rm at}(\theta)&=\bigotimes_A D_A(\theta)\Omega_A,\\
\Omega(\theta)&=U(\theta)\Omega_{\rm at}(\theta)
\end{aligned}
\end{equation}
is a global normalized smooth periodic ground section. Its spectrum and unique-ground gap are independent of $\theta$. Consequently the Berry connection $\mathcal A=-i\langle\Omega,d\Omega\rangle$ is global and
\begin{equation}
C_{\rm MB}=\frac1{2\pi}\int_{\mathbb T^2}d\mathcal A=0.
\end{equation}

Physical seam currents are derivatives of $H(\theta)$, including its higher-body terms. With the chosen orientation, the zero-temperature antisymmetric adiabatic conductance is $(e^2/\hbar)\mathcal F_{xy}(\theta)$, where $\mathcal F_{xy}=2\operatorname{Im}\langle\partial_{\theta_x}\Omega,\partial_{\theta_y}\Omega\rangle$. Therefore its finite-volume twist average is exactly
\begin{equation}
\frac1{(2\pi)^2}\int_{\mathbb T^2}\sigma_{xy}^{(L)}(\theta)\,d^2\theta
=\frac{e^2}{h}C_{\rm MB}=0.
\end{equation}
This is the many-body boundary-twist formulation of Hall response~\cite{NiuThoulessWu1985}. A global section does not alone imply pointwise zero curvature at finite size. For a thermodynamic sequence of this fixed finite-range model, local interaction bounds and the all-twist gap are uniform. Flux-insensitivity then makes the fixed-twist conductance approach its twist average, also for even CAR interactions~\cite[Sec.~1.2 and Prop.~1.2]{BachmannEtAl2018}. Thus the thermodynamic charge Hall conductance is zero. Resource growth with compiler accuracy is a separate limit and is not taken simultaneously here.

Wang and Zhang's Eq.~(7) explicitly asserts a Hall identification. Their Eqs.~(9)--(13) prove the identity between the Green integral $N_2$ and the zero-frequency Chern number $C_1$~\cite{WangZhang2012}. We retain that matrix result. The additional reduction of the physical current response to $N_2$ is not derived by that homotopy and is not imported here. Differentiating our gauged correlated-hopping interactions produces current vertices beyond a purely bilinear current. No cancellation of those contributions or interaction-dependent field-response terms is assumed~\cite{PeraltaGavenskySachdevGoldman2023}. This distinction attributes no unstated interaction restriction to Wang and Zhang and does not dispute their matrix homotopy.

\section{Formal scope and evidence}\label{app:formal}
The accepted new development has five proof modules. \texttt{TraceConsequences} contains eight theorems: elimination from supplied scalar identities, covariance correction, the two rank-defect implications, coefficient bounds, visible-trace bounds and contradiction. Its rank variables are real scalar parameters; it does not prove a physical rank theorem. \texttt{RationalTargets} contains twelve theorems on exact targets, weak-pole affine energy expressions, positivity/normalization, error budgets and regression arithmetic. \texttt{WeakPoleBounds} contains five theorems, including \eqref{eq:residentity}, the actual complex scalar resolvent bound, finite paired sums and existence of arbitrarily small positive error budgets with fixed positive energy lower bounds. It is not an infimum, supremum or formal limit theorem.

\texttt{FiniteTargetData} adds six theorems and two definitions for explicit finite pole/weight sums. The factor four in its moment sum assumes the external two-sign/rank-two interpretation. \texttt{RegressionControls} proves three positive countermodels guarding vacuum stability, the gap coefficient and the invalid interpretation of energy as a response-error floor. Together these are 34 theorems and two definitions. One reimport/audit module and four expected-failure modules bring the new module total to ten. The four failures are intentional tests of false strengthened statements, not additional accepted theorems.

The extension's clean rebuild and declaration-wise audit used Lean 4.35.0. Its axiom union is \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no \texttt{sorryAx} appears. Failed development attempts, commands and source snapshots are retained. The inherited 32-theorem development was inspected at source/signature level, not freshly rebuilt. Its 12 equal-Gram, 14 capacity/parity and six scalar-witness theorems do not supply the physical CAR representation, actual spectral eigenspaces or orthogonal antiunitary completion.

The remaining proof-assistant bridge is therefore explicit: the physical trace and ground hypotheses must imply the scalar assumptions; complete Lehmann ranks must imply charged-sector multiplicity bounds; and scalar diagonal estimates must imply the matrix operator-norm statement. The finite Hamiltonians, atomic stabilization, Kramers sufficiency, compactness and lattice topology retain analytic proofs. Combining theorem totals does not close these gaps.

\section{Prior work and source access}\label{app:literature}
The inspected auxiliary papers provide direct precedents. Gramsch--Balzer--Eckstein--Kollar construct a hybridization representation from Lehmann data~\cite[Sec.~II.D]{GramschBalzerEcksteinKollar2013}. Balzer--Eckstein construct a larger quadratic bath Hamiltonian whose physical block solves the Dyson equation under their displayed local-self-energy assumption~\cite[Sec.~II.B--D]{BalzerEckstein2014}. Gramsch--Potthoff use orthonormal-row completion to produce virtual orbitals and recover the physical Green sector~\cite[Sec.~III.B]{GramschPotthoff2015}. These are direct credits, not merely dilation analogies. Deutsch's discussion of adjacent-sector unitary freedom and binomial capacities is used narrowly; no endorsement of that paper's broader complexity claims is intended~\cite{Deutsch2022}. O\~na et al. purify reduced density data in enlarged spaces whose auxiliaries are traced out, whereas Theorem~\ref{thm:stable} assigns a specified complete spectator spectrum~\cite{OnaEtAl2026}. Pairault--S\'en\'echal--Tremblay and Chiarotti--Marzari--Ferretti precede positive-pole and exact rational manipulations~\cite{PairaultSenechalTremblay2000,ChiarottiMarzariFerretti2022}.

For the finite obstruction, classical centroid and moment relations receive credit before the derivation. The proposed contribution is their particular combination with complete physical rank data and full-Fock vacuum/full constraints, including the dark dimensions. No claim is made to a new general principle of detecting many-body forces spectroscopically. For topology, the cited interacting examples concern different symmetry and interaction settings; those distinctions refine the comparison but do not erase their precedence~\cite{Gurarie2011,YouWangOonXu2014,HeWuMengLu2016,ZhaoMaiBradlynPhillips2023,PangburnGingras2026}. Pole/zero reductions require their stated invertibility assumptions~\cite{BlasonFabrizio2023}; they do not establish a universal equality to transport.

The original comparison corpus preserves 28 version-pinned public primary PDFs, acquisition metadata and targeted inspection passages. For the explicit Hall-response argument, the full v3 HTML of Bachmann et al. was additionally inspected at its CAR extension, uniform-gap assumption and flux-insensitivity proposition. Niu--Thouless--Wu bibliographic metadata and abstract were verified; its full original text was not newly inspected. Full texts of Smith (1966), Coleman (1963), French--Ratcliff (1971), and Koltun (1974) were not acquired. Their bibliographic or abstract-supported historical credit is retained without invented equation or theorem numbers. The full Turkowski--Freericks erratum was also unavailable; the present CAR derivation is independent and cites that work only for the moment tradition. The saved bibliography corrects the Knill--Laflamme DOI to \href{https://doi.org/10.1103/PhysRevA.55.900}{10.1103/PhysRevA.55.900} and distinguishes the main Turkowski--Freericks article from its erratum.

No inspected source states the exact retained conjunction or displayed inequality, but this limited comparison does not establish priority. Historical access gaps and specialist comparison remain open. The sharp positive fixed-dictionary asymptotic is deferred from this article because its approximation-theory comparison is incomplete.

\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}